\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdfauthor={Eren Ercan},pdftitle={Sharp log determinant bounds along the ridge path from traces and sampled values}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}

\theoremstyle{remark}

\title[Sharp log determinant bounds along the ridge path]{Sharp log determinant bounds along the ridge path from traces and sampled values}
\author{Eren Ercan}
\email{eren321@gmail.com}
\date{}
\hypersetup{pdfkeywords={Log determinant, ridge regression, effective dimension, spectral moments, Gauss-Radau quadrature, complete monotonicity}}
\begin{document}
\begin{abstract}
Given finitely many initial power traces and values of the log
determinant with consecutive derivatives at prescribed ridges, we find
two spectra that bound the entire log determinant path. Their roles
interchange at observations of odd multiplicity. After division by
the signed interpolation polynomial the two errors are completely
monotone. For the trace and squared Frobenius norm alone the spectra
are explicit. They sharpen the Bai--Golub bounds at every ridge
unless the corresponding quadrature weights are integers, and give
simultaneous sharp bounds for effective dimension and inverse powers.
\end{abstract}
\maketitle

\section{Two lists of eigenvalues}
A low rank approximation often leaves a spectral tail for which one
knows the sum, the sum of squares and a bound on the first omitted
eigenvalue. The question is how much this tail can change a determinant
as one varies the regularization. A related motivating example is the
finite height determinant in \cite[\S3.4]{guide}, after removal of the
null space. The result here concerns ordinary finite determinants.

For a feasible pair $S=\sum x_i$, $Q=\sum x_i^2$ of $n$ nonnegative
numbers define a list $L(S,Q)$ as follows. Use $n$ zeros for $S=0$.
Otherwise put $k=\lceil S^2/Q\rceil$. For $k=1$ use one entry $S$ and
$n-1$ zeros. For $k\ge2$ take $n-k$ zeros, one $a$ and $k-1$ copies of
$b$, where
\begin{equation}\label{ab}
 a=\frac{S-\sqrt{(k-1)(kQ-S^2)}}k,\qquad
 b=\frac{S+\sqrt{(kQ-S^2)/(k-1)}}k.
\end{equation}
For $0\le A\le MI_n$ Hermitian, set $S=\operatorname{tr} A$,
$Q=\operatorname{tr} A^2$ and form
\[
 L=L(S,Q),\qquad
 U=M\mathbf1-L(nM-S,nM^2-2MS+Q).
\]
Write $F_X(t)=\sum_{x\in X}\log(t+x)$ for a list and
$F_A(t)=\log\det(tI+A)$.

\begin{theorem}\label{main}
Both lists are realizable with the given data. On $t>0$ the functions
\[
 F_A-F_L,\qquad F_U-F_A
\]
are completely monotone. Thus each is nonnegative, with derivatives
alternating in sign to every order. For each inequality, equality at one
$t$ in any order forces the corresponding spectrum, with multiplicities.
\end{theorem}

Bai and Golub \cite[\S2]{bg} bound the log determinant and inverse
trace by two-node Gauss--Radau quadrature. Applying their bounds to
$tI+A$ separately at each $t$ gives two curves. Section~\ref{sec:radau}
computes the improvement available from integral multiplicities.
Section~\ref{sec:jets} treats the case where values
and derivatives are already known at some points of the curve.

Rodin \cite{rodin} determined the sharp arithmetic--geometric mean
bounds at fixed variance. Related extremizers for power sums of
probability vectors occur in Sakai and Iwata \cite{si}. Here the lower
wall for the shifted eigenvalues is $t$ and the upper wall is $t+M$.
Retaining both walls gives simultaneous sharp bounds for differences
between regularizations, even where a bound using positivity alone
would allow a zero determinant.

\section{Proof}
\begin{lemma}\label{third}
For $f\in C^3[0,M]$ with $f'''\ge0$ one has
\[
 \sum_{x\in L} f(x)\le\operatorname{tr} f(A)\le\sum_{x\in U} f(x).
\]
If $f'''>0$, the optimizing lists are unique up to permutation.
\end{lemma}
\begin{proof}
First suppose $f'''>0$. Minimize the sum on the compact set with both
moments fixed. We claim that in any positive triple $x\le y\le z$
of a minimizer one must have $y=z$. Indeed, fixing the first two
moments of the triple fixes the first two coefficients $s,p$ in
\[
 P_d(u)=u^3-su^2+pu-d.
\]
If $x\le y<z$, decreasing $d=xyz$ a little keeps three positive
roots and strictly decreases the largest. For a double root $x=y$
this follows since the local maximum of the cubic moves above zero.
Thus the perturbation respects the cap. At distinct roots $r_i$ the
derivative of the sum with respect to $d$ is
\[
 \sum_{i=1}^3 \frac{f'(r_i)}{\prod_{j\ne i}(r_i-r_j)}
   =f'[r_1,r_2,r_3]>0.
\]
The last expression is a divided difference, positive by the mean
value theorem. Continuity covers a double root at the starting point.
Decreasing $d$ therefore improves the sum.

Consequently among $k$ positive entries all but possibly the smallest
are equal. If $k\ge2$, solving the two moment equations gives
\eqref{ab}, with positivity equivalent to $S^2>(k-1)Q$, while
$S^2\le kQ$. The cases $k=0,1$ follow directly. This proves existence
within the cap as well as uniqueness. Apply the minimum result to
$-f(M-x)$ on the reflected list to obtain the maximum. For a weak
third derivative inequality use $f(x)+\varepsilon x^3$ and let
$\varepsilon$ decrease to zero.
\end{proof}

\begin{proof}[Proof of Theorem \ref{main}]
For every integer $j\ge0$ the function
$(-1)^j\partial_t^j\log(t+x)$ has third derivative in $x$ equal to
$(j+2)!/(t+x)^{j+3}$. Apply Lemma \ref{third}.
\end{proof}

\section{Regularization and truncation}
Put $d_A(t)=\operatorname{tr} A(tI+A)^{-1}$ and use the analogous
notation for lists.
\begin{corollary}\label{path}
For $0<t<s$ and $p>0$ one has
\begin{align*}
 d_L(t)&\le d_A(t)\le d_U(t),\\
 F_U(s)-F_U(t)&\le F_A(s)-F_A(t)\le F_L(s)-F_L(t),\\
 \sum_{x\in U}(t+x)^{-p}
 &\le\operatorname{tr}(tI+A)^{-p}\le\sum_{x\in L}(t+x)^{-p}.
\end{align*}
All endpoints are attained simultaneously on the indicated lists.
\end{corollary}
\begin{proof}
Use $d_A=n-tF_A'$ and integrate the first derivative bounds. For
arbitrary real $p>0$ apply the lemma to $-(t+x)^{-p}$.
\end{proof}

A known prefix of the spectrum is handled by subtracting its moments
and reducing $n$. Use the last known eigenvalue as the cap. Append the
prefix to each optimizing tail to see that no information is lost in
this procedure. If only a cap on the rank is available, one can instead
pad the nonzero spectrum by zeros up to that cap and restore the known
zero terms afterwards.

\begin{example}
For a five-dimensional tail with $S=5$, $Q=7$ and $M=2$ the lower
list is $(0,1/2,3/2,3/2,3/2)$ and the upper list its reflection
about $1$. Hence
\[
 \frac{375}{16}\le\det(I+A)\le\frac{405}{16},\qquad
 \frac{32}{15}\le d_A(1)\le\frac{34}{15}.
\]
The increase from ridge $1$ to ridge $2$ lies between the logarithms
of the ratios on the upper and lower lists. Evaluating those ratios
on fixed lists avoids combining incompatible extrema at the two ends.
\end{example}

\section{The difference from Gauss--Radau bounds}\label{sec:radau}
Interpret a spectrum as its counting measure, allowing real weights
in auxiliary formulas. For $S>0$ put
\[
 \rho=S^2/Q,\qquad L_*=(n-\rho)\delta_0+\rho\,\delta_{Q/S}.
\]
Use $n\delta_0$ at $S=0$. Define $U_*$ by applying the same construction
to $MI-A$ and reflecting about $M/2$. The corresponding log
determinant sums $F_{L_*}$ and $F_{U_*}$ are the Bai--Golub
quadratures with endpoints $t$ and $t+M$. Indeed the two weights
and second node follow by matching mass and both moments after
translation.

\begin{theorem}\label{radau}
The differences $F_L-F_{L_*}$ and $F_{U_*}-F_U$ are completely
monotone. Each vanishes identically if the corresponding quadrature
has integral masses. Otherwise every alternating derivative is
strictly positive. For any consecutive pair $Y,X$ in
\[
 L_*,\quad L,\quad A,\quad U,\quad U_*,
\]
put $\Delta=\int x^3\,d(X-Y)$. For $j\ge0$,
\[
 \frac{(j+2)!\Delta}{6(t+M)^{j+3}}
 \le (-1)^j(F_X-F_Y)^{(j)}(t)
 \le \frac{(j+2)!\Delta}{6t^{j+3}} .
\]
\end{theorem}
\begin{proof}
For $f'''\ge0$ interpolate $f$ at zero and doubly at $Q/S$ by a
quadratic. The remainder has the sign of $x(x-Q/S)^2$, and is
strictly positive off those nodes for $f'''>0$. Thus the Radau sum
is a lower bound. Reflection gives the other side. Matching the
weights with eigenvalue counts is possible precisely for integral
weights, giving the strictness assertion by Lemma~\ref{third}.
For any consecutive pair, subtract from
$(-1)^j\partial_t^j\log(t+x)$ a multiple of $x^3$ using the minimum
or maximum third derivative divided by six. Applying the comparison
with the appropriate sign proves the bounds.
\end{proof}

\section{Values at several ridges}\label{sec:jets}

Fix $n$ and $M>0$. Suppose the available data are the power traces
of orders $1,\ldots,m$ and
\[
 F_A^{(j)}(t_i),\qquad 0\le j<r_i,\quad 1\le i\le h,
\]
at distinct positive $t_i$, where $m,h\ge0$ and $r_i\ge1$.
The first derivative is the inverse trace. Set
\[
 W(x)=\prod_{i=1}^h(x+t_i)^{r_i},\qquad D=m+\deg W,
 \qquad J(t)=(-1)^D W(-t).
\]
Assume feasibility on $[0,M]$. For power sums alone, extremal
coefficient comparisons were established by Mani and Mittal
\cite{mm}. Here each observed value constrains a different
evaluation of the characteristic polynomial.

\begin{theorem}\label{jets}
There are unique sorted feasible lists $X^+,X^-$ such that for
every feasible $Y$ both functions
\[
 \frac{F_{X^+}(t)-F_Y(t)}{J(t)},\qquad
 \frac{F_Y(t)-F_{X^-}(t)}{J(t)}
\]
are completely monotone on $t>0$, with removable singularities
filled in. Every alternating derivative of a quotient is positive
unless its two lists agree. Each extremal list has at most $D$
distinct interior entries. Thus a single pair gives the sharp
bounds at all unsampled ridges and for the first unreported
derivative at each sampled ridge, with the orientation given by $J$
or its first nonzero derivative.
\end{theorem}

\begin{proof}
Sort in increasing order. For two feasible lists $X,Y$ put
\[
 H(x)=\sum_{i=1}^n(\mathbf1_{x<X_i}-\mathbf1_{x<Y_i}),
 \qquad 0<x<M .
\]
For any smooth $f$ the difference of the sums is $\int H f'$.
The derivatives of the observed functions span all $p/W$ with
$\deg p<D$ by partial fractions. Thus $H/W$ annihilates
polynomials of degree below $D$. The nonempty intervals between
$X_i$ and $Y_i$ have signs $\operatorname{sgn}(X_i-Y_i)$.
Intervals of opposite signs are disjoint and appear in index order.
Consequently $H$ has the same sequence of signs, after deleting
zeros and merging consecutive equal signs. If $X\ne Y$, at least
$D$ sign changes are necessary. With fewer changes a polynomial
having a root between successive runs could be signed to agree
with $H$, contradicting annihilation.

Choose $X^+$ maximizing $\sum_i g(X_i)$ on the compact fibre, where
$g'(x)=x^D/W(x)$. We claim that the signs of $X^+-Y$ cannot
contain an alternating subsequence of length $D+1$ ending negative.
If they do, call the selected entries of $X^+$ in order
$u_1,\ldots,u_{D+1}$. Replace the polynomial
\[
 P(z)=\prod_i(z-u_i)\quad\text{by}\quad
 P_\varepsilon(z)=P(z)-\varepsilon W(z).
\]
A simple root moves initially in direction $(-1)^{D+1-i}$, opposite
to the selected sign. A run of equal entries in the selection can
only be a pair with signs $+,-$, because $Y$ is ordered. At such
a double root the quadratic coefficient of $P$ is positive, and
the perturbation splits the root into two real roots. At zero and
$M$ the forced directions are inward, with no possible double
selection. Hence the new roots are simple and in $[0,M]$ for all
small $\varepsilon>0$.

The top $m$ coefficients after the leading term stay fixed, preserving
the power sums by Newton's identities. At $-t_i$ the polynomial and
its first $r_i-1$ derivatives are unchanged, preserving the log
determinant observations. Along this perturbation the derivative
of the selected sum of $g$ equals
\[
 \sum_{P_\varepsilon(u)=0}
 \frac{g'(u)W(u)}{P_\varepsilon'(u)}=1
\]
by the leading coefficient in Lagrange interpolation of $x^D$.
Continuity down to zero contradicts maximality. For the minimizing
list $X^-$ reverse the perturbation and the forbidden final sign.
The same perturbations at $D+1$ distinct interior roots, in either
direction, prove the support bound.

Thus $H$ for $X=X^+\ne Y$ has precisely $D$ sign changes and ends
positive. For $X=X^-\ne Y$ it ends negative. By polynomial division
and annihilation,
\[
 \frac{F_X(t)-F_Y(t)}{J(t)}
  =(-1)^D\int_0^M\frac{H(x)}{W(x)(t+x)}\,dx .
\]
This also fills in the sampled ridges. For the $j$th alternating
derivative replace $(t+x)^{-1}$ inside by $j!(t+x)^{-j-1}$.
Subtract its polynomial interpolant at the $D$ sign changes, using
one point between adjacent sign runs and the zero interpolant for
$D=0$. The remainder has sign $(-1)^D$ times the sign of the monic
nodal polynomial, by the interpolation remainder formula. This
gives both strict inequalities and uniqueness.
\end{proof}

With one value $F_A(t_1)$ in addition to two traces, the two
bounding lists exchange roles across $t_1$. Measuring the inverse
trace there as well eliminates this exchange. To construct the
lists, enumerate the integer multiplicities of the two walls and
at most $D$ ordered interior values. Each pattern admits at most
one feasible list, since two different lists with those multiplicities
would have at most $D-1$ sign changes in their difference. Thus
there are $O_D(n^{D+1})$ candidates for fixed $D$. Their constraints
are polynomial after exponentiating the observed log determinants
and clearing denominators in the derivatives. Compare determinants
at any unsampled positive ridge and use its orientation to identify
both lists.


\begin{thebibliography}{9}\raggedright
\bibitem{bg} Z. Bai and G. H. Golub, \emph{Bounds for the trace of
the inverse and the determinant of symmetric positive definite
matrices}, Ann. Numer. Math. \textbf{4} (1997), \href{https://web.cs.ucdavis.edu/~bai/publications/baigolub96.pdf}{29--38}.
\bibitem{mm} S. Mani and P. Mittal, \emph{Beyond the square-root
barrier: sharp coefficient inequalities and extremal rooted forests},
\href{https://hexagonmath.org/pdf/2612.05296v1}{Hexagon 2612.05296v1} (2026).
\bibitem{guide} OpenAI, \emph{The arithmetic tensor curve. A guide to Papers I--XXIX}, Family 389, December 30, 2026, \href{https://github.com/openai/math/blob/main/preprints/The-arithmetic-tensor-curve-December-30-2026/guide/guide.pdf}{guide}.
\bibitem{rodin} B. Rodin, \emph{Variance and the inequality of arithmetic
and geometric means}, 2014, \href{https://arxiv.org/abs/1409.0162}{arXiv:1409.0162}.
\bibitem{si} Y. Sakai and K. Iwata, \emph{Sharp bounds between two
R\'enyi entropies of distinct positive orders}, 2016,
\href{https://arxiv.org/abs/1605.00019}{arXiv:1605.00019}.
\end{thebibliography}
\end{document}